\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={The sharp pair entropy constant on every multislice}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\Ent}{Ent}
\newcommand{\E}{\mathbb E}
\newcommand{\Q}{Q}
\newcommand{\PP}{\mathcal P}
\newcommand{\rr}{\mathbf r}
\title{The sharp pair entropy constant on every multislice}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
We determine the optimal constant for the sum of the two-site conditional
entropies on words with arbitrary prescribed positive colour multiplicities.
The answer is the minimum over identifications of colours proposed by
Bristiel and Caputo. We obtain the lower bound by successively merging
two colour classes with the least energy per pair of sites. These
energies form a nondecreasing sequence, which allows the sharp binary
inequalities to be summed without loss. We also reduce the minimum
over set partitions to at most $m-1$ tests for $m$ colours.
\end{abstract}

\section{The formula}

Let $m\ge 2$, let $\rr=(r_1,\ldots,r_m)$ be a vector of positive
integers, and put $n=\sum_i r_i$. The multislice $\Omega_{\rr}$ is
the set of words of length $n$ in which colour $i$ occurs $r_i$ times.
Let $\mu$ be uniform on $\Omega_{\rr}$. For $f:\Omega_{\rr}\to[0,\infty)$
write $f^{ab}(w)=f(w^{ab})$, where $w^{ab}$ exchanges the letters in
positions $a,b$. With $\Phi(t)=t\log t$, $\Phi(0)=0$, and natural logarithms,
set
\[
 \Ent_\mu(f)=\mu[\Phi(f)]-\Phi(\mu[f]),\qquad
 \psi(s,t)=\frac{\Phi(s)+\Phi(t)}2-\Phi\left(\frac{s+t}2\right).
\]
Given all positions except $a,b$, there is either a unique completion
or a uniform choice between two completions. Thus the sum of the mean
conditional entropies with unit weight on every unordered pair is
\[
 \Q_{\rr}(f)=\sum_{1\le a<b\le n}\mu[\psi(f,f^{ab})].
\]
Let $\kappa(\rr)$ be the largest constant for which
$\kappa(\rr)\Ent_\mu(f)\le \Q_{\rr}(f)$ holds for every such $f$.

A partition $\PP$ of $[m]=\{1,\ldots,m\}$ identifies the colours in
each block $A$ to give a single colour of multiplicity $R_A=\sum_{i\in A}r_i$.
Write
\[
 L(\PP)=\log\frac{n!}{\prod_{A\in\PP}R_A!},
 \qquad
 d(\PP)=\sum_{\{A,B\}\subseteq\PP} R_A R_B
       =\frac12\sum_{A\in\PP}R_A(n-R_A),
\]
where the first sum runs over unordered pairs of distinct blocks.
These are the logarithm of the number of resulting words and the
number of exchanges changing any one such word, respectively.

\begin{theorem}\label{thm:main}
For every $\rr$ as above,
\begin{equation}\label{eq:main}
 \kappa(\rr)=(\log 2)\min_{\PP:\,|\PP|\ge 2}\frac{d(\PP)}{L(\PP)}.
\end{equation}
For any minimizing partition, the indicator of all refinements of
a fixed word in its block colours attains equality.
\end{theorem}

This proves the conjecture of Bristiel and Caputo
\cite[Remark~4.2, equation~(4.19)]{BC}. Their Theorems~1.9 and~1.12
give the permutation and binary cases. Vaseghi \cite{Vaseghi} treated
equal multiplicities by conditioning on the positions of one colour
and averaging over that colour. We instead use a sequence of
two-colour conditional spaces chosen separately for each $f$.
We give a proof of the binary input in Section~\ref{sec:binary}.

The partition into single colours is allowed in \eqref{eq:main}, but
can fail to minimize it. For instance, $\rr=(4,4,1)$ has $630$ words
and degree $24$. Merging the two colours of multiplicity four gives
$9$ words and degree $8$. This improves the bound since $630<9^3$.

\section{Successive mergers}

Fix $f$. For a uniform original word $w$, let $w_\PP$ be its word of
block colours, with law $\mu_\PP$. Each such word has exactly
$\prod_{A\in\PP}(R_A!/\prod_{i\in A}r_i!)$ original refinements.
Consequently $\mu_\PP$ is uniform. Write
\[
 f_\PP(u)=\E_\mu[f(w)\mid w_\PP=u],\qquad
 H(\PP)=\Ent_{\mu_\PP}(f_\PP).
\]
For disjoint nonempty sets of colours $A,B$, write $I_{ab}^{A,B}(w)$
for the indicator that one of $w_a,w_b$ lies in $A$ and the other in $B$.
Define
\[
 W(A,B)=\sum_{a<b}\mu[I_{ab}^{A,B}\,\psi(f,f^{ab})],
 \qquad x(A,B)=\frac{W(A,B)}{R_A R_B}.
\]
Here $R_A$ denotes the sum of multiplicities over any set $A$.
Crucially, $W$ always uses the original $f$. It is nonnegative,
symmetric and additive over disjoint unions in each argument.

\begin{lemma}\label{lem:step}
Suppose $\PP'$ is formed from $\PP$ by merging blocks $A,B$. Then
\[
 (\log 2)\bigl(H(\PP)-H(\PP')\bigr)
 \le x(A,B)\bigl(L(\PP)-L(\PP')\bigr).
\]
\end{lemma}
\begin{proof}
Fix a $\PP'$-word $v$. Its $\PP$-refinements are uniform binary
assignments of $A,B$ to the $R_A+R_B$ positions labelled $A\cup B$,
with $R_A$ copies of $A$. On these assignments, $f_\PP$ has mean
$f_{\PP'}(v)$. Averaging their entropy over $v$ gives
$H(\PP)-H(\PP')$ by expansion of the two entropies. Also
\[
 L(\PP)-L(\PP')=\log\binom{R_A+R_B}{R_A}.
\]
By Theorem~\ref{thm:binary} on each of these binary spaces, it
therefore suffices to bound their average pair energy by $W(A,B)$.

For each fixed $a,b$, swapping them maps the original refinements of
$u$ bijectively onto those of $u^{ab}$. Hence
$f_\PP(u^{ab})=\E_\mu[f^{ab}\mid w_\PP=u]$. Joint convexity of $\psi$
(proved in Section~\ref{sec:binary}) gives
\[
 \psi(f_\PP(u),f_\PP(u^{ab}))
 \le \E_\mu[\psi(f,f^{ab})\mid w_\PP=u].
\]
The indicator $I_{ab}^{A,B}$ is determined by $u$. Multiplying by it,
averaging and summing over $a<b$ gives the required bound. Indeed, the
indicator selects precisely the exchanges of unlike labels within the
binary space, and like labels give zero energy.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Set
\[
 T=\max_{\PP:\,|\PP|\ge2}\frac{L(\PP)}{d(\PP)}.
\]
In this finite maximum both quantities are positive. Thus $L(\PP)\le
T d(\PP)$ for all partitions, including the one-block partition where
both sides vanish.

Start with the partition $\PP_0$ into single colours. At step $k$,
choose distinct blocks $A,B$ in $\PP_k$ minimizing $x(A,B)$, record
$x_k=x(A,B)$ and merge them to obtain $\PP_{k+1}$. Break ties
arbitrarily. The process ends at $\PP_h$ with $h=m-1$. For every
remaining block $C$,
\[
 x(A\cup B,C)=\frac{R_A x(A,C)+R_B x(B,C)}{R_A+R_B}\ge x_k.
\]
All other pairs retain their previous values, so
$0=x_{-1}\le x_0\le\cdots\le x_{h-1}$, where we set $x_{-1}=0$.

Write $L_k=L(\PP_k)$ and $d_k=d(\PP_k)$. At the same step $d_k-d_{k+1}
=R_A R_B$, and the sum of $W$ over all pairs of blocks decreases
by exactly $W(A,B)$ by additivity. Initially this sum is $\Q_{\rr}(f)$,
since exchanges of identical colours contribute zero. It ends at zero.
Consequently
\[
 \Q_{\rr}(f)=\sum_{k=0}^{h-1} x_k(d_k-d_{k+1}).
\]
Now $H(\PP_0)=\Ent_\mu(f)$ and $H(\PP_h)=L_h=d_h=0$.
Summing Lemma~\ref{lem:step} and collecting coefficients gives
\begin{align*}
 (\log 2)\Ent_\mu(f)
 &\le \sum_{k=0}^{h-1} x_k(L_k-L_{k+1})
  =\sum_{k=0}^{h-1} (x_k-x_{k-1})L_k\\
 &\le T\sum_{k=0}^{h-1} (x_k-x_{k-1})d_k
  = T\Q_{\rr}(f).
\end{align*}
The ordering of the mergers makes every coefficient in the second
sum nonnegative. The constant $T$ is independent of that ordering.

For sharpness fix $\PP$ with at least two blocks and a $\PP$-word $u$.
Set $f(w)=\mathbf 1_{\{w_\PP=u\}}$ and $p=\exp(-L(\PP))$.
Then $\Ent_\mu(f)=pL(\PP)>0$. For each of the $d(\PP)$ pairs
changing $u$, the two events $w_\PP=u$ and $w_\PP=u^{ab}$ are disjoint
and each has probability $p$. The kernel is $\psi(1,0)=(\log 2)/2$
on their union and zero elsewhere. All other pairs have zero energy.
Thus $\Q_{\rr}(f)=p\,d(\PP)\log 2$. Taking a maximizer of $L/d$
proves \eqref{eq:main} and the equality assertion.
\end{proof}

\section{Which identifications need to be tested?}

\begin{corollary}\label{cor:short}
Order the colours so that $r_1\ge\cdots\ge r_m$. In \eqref{eq:main}
it suffices to use the $m-1$ profiles
\[
 (r_1+\cdots+r_k,r_{k+1},\ldots,r_m),\qquad 1\le k<m.
\]
\end{corollary}
\begin{proof}
Use $T$ from the proof of the theorem. For positive integers $x,y$ put
\[
 b(x,y)=\frac{1}{xy}\log\binom{x+y}x
       =\frac1{xy}\sum_{i=1}^x\sum_{j=1}^y
                 \log\frac{i+j}{i+j-1}.
\]
The second equality follows by telescoping the products. This rectangular
average decreases strictly in each argument, since each new row or column
is strictly smaller, entry by entry, than the preceding one.

For all partitions the score $L-Td$ is nonpositive. Merging blocks of
sizes $x,y$ changes it by $xy(T-b(x,y))$. Fix a maximizing partition
for $L/d$, so its score is zero. Suppose it has a block containing
at least two colours. Split off any one colour of multiplicity $x$,
leaving mass $y>0$ in the block. Since the split cannot increase
the score, $T-b(x,y)\ge0$. If some other original block of the partition
has mass $z>x$, merging it with the remainder of mass $y$ after the split
would increase the score by
\[
 zy(T-b(z,y))>xy(T-b(x,y)).
\]
This exceeds the loss in the split and contradicts maximality.

Thus each individual multiplicity in a nonsingleton block is at least
the total mass of every other block. Two nonsingleton blocks would
each have strictly greater mass than the other. Hence there is at most
one, and it consists of the largest multiplicities, up to choices among
ties. If all blocks are singletons, use $k=1$.
\end{proof}

\section{The binary inequality}\label{sec:binary}

We give a self-contained proof of the Bernoulli--Laplace theorem of
Bristiel and Caputo \cite[Theorem~1.12]{BC}. We follow their conditioning
argument, also given in \cite[Appendix~A]{Vaseghi}, with a short calculus
proof of the two-point estimate.

\begin{theorem}\label{thm:binary}
Let $q\ge 2$, $1\le s<q$, and let $\nu$ be uniform on binary words of
length $q$ with $s$ ones. For every nonnegative $g$ on these words,
\[
 s(q-s)\log 2\,\Ent_\nu(g)
 \le \log\binom qs\,\Q_{(s,q-s)}(g).
\]
Every singleton indicator attains equality.
\end{theorem}

\begin{proof}
For $0<p<1$ put $h(p)=-\Phi(p)-\Phi(1-p)$, extended continuously to
$[0,1]$, and set
\[
 \psi_p(a,b)=p\Phi(a)+(1-p)\Phi(b)-\Phi(pa+(1-p)b).
\]
This kernel is jointly convex. Indeed, its second derivative along
$(x,y)$ at $a,b>0$ is $p(1-p)(bx-ay)^2/[ab(pa+(1-p)b)]$, and continuity
extends convexity to the boundary. We claim that for $a,b\ge 0$,
\begin{equation}\label{eq:binary-sym}
 \frac{\psi_p(a,b)+\psi_p(b,a)}2
 \le \frac{h(p)}{\log 2}\,\psi(a,b).
\end{equation}
Write $A(u)=\log 2-h((1+u)/2)$ for $-1\le u\le1$.
For fixed $v\in[0,1]$ put $c=A(v)/\log 2\le1$ and $F(u)=A(uv)-cA(u)$.
Then $F(0)=F(1)=F'(0)=0$, and for $0<u<1$,
\[
 F''(u)=\frac{v^2-c-v^2(1-c)u^2}{(1-u^2v^2)(1-u^2)}.
\]
If $F(z)<0$ for some $0<z<1$, the mean value theorem on $[0,z]$ and
$[z,1]$ gives $0<x<z<y<1$ with $F'(x)<0<F'(y)$. Applying it to $F'$
on $[0,x]$ and $[x,y]$ gives $0<r<x<t<y$ with $F''(r)<0<F''(t)$,
contradicting the nonincreasing numerator. Thus $A(uv)\ge cA(u)$ on
$[0,1]$. When $a+b>0$, take $u=|a-b|/(a+b)$ and $v=|2p-1|$.
Since $A$ is even, the left side of \eqref{eq:binary-sym} is
$(a+b)(A(u)-A(uv))/2$, while $\psi(a,b)=(a+b)A(u)/2$. This proves
\eqref{eq:binary-sym}, including the trivial case $a=b=0$.

We induct on $q$, the case $q=2$ being immediate since the only pair
resamples the whole word. Write $\eta_x$ for the bit at position $x$,
$g^{xy}(\eta)=g(\eta^{xy})$, $p=s/q$, $N=\binom qs$ and
$Q=\Q_{(s,q-s)}(g)$. Expanding the entropy definition gives
\[
 \Ent_\nu(g)
 =\frac1q\sum_x \E_\nu[\Ent(g\mid\eta_x)]
  +\frac1q\sum_x \Ent_\nu(\E_\nu[g\mid\eta_x]).
\]
Given $\eta_x=1$ or $0$, the remaining word is uniform with $s-1$ or
$s$ ones, respectively. For each word and each unequal pair, the
positions outside the pair include $s-1$ ones and $q-s-1$ zeros. Hence
induction on the conditional spaces gives
\[
 \frac1q\sum_x \E_\nu[\Ent(g\mid\eta_x)]
 \le \left(\frac{\log\binom{q-1}{s-1}}{q(q-s)}
          +\frac{\log\binom{q-1}s}{qs}\right)\frac{Q}{\log 2}
 =\frac{(\log N-h(p))Q}{s(q-s)\log 2}.
\]
A one-word conditional space contributes zero, as does its displayed
logarithm. The last equality uses $\binom{q-1}{s-1}=pN$ and
$\binom{q-1}s=(1-p)N$.

Starting with a uniform word given $\eta_x=1$, exchange $x$ with a
uniformly chosen zero at $y$. This gives the uniform law given
$\eta_x=0$, since each output has exactly $s$ reverse choices. The
entropy of the conditional mean at $x$ is $\psi_p$ of the two conditional
means in that order. Convexity applied to this coupling therefore gives
\[
 \frac1q\sum_x \Ent_\nu(\E_\nu[g\mid\eta_x])
 \le \frac1{s(q-s)}\sum_{x\ne y}
 \E_\nu\!\left[\eta_x(1-\eta_y)\psi_p(g,g^{xy})\right].
\]
The involution $(\eta,x,y)\mapsto(\eta^{xy},y,x)$ preserves the weight
and reverses the arguments of $\psi_p$. We may thus symmetrize the
kernel and apply \eqref{eq:binary-sym}. Each unequal unordered pair
occurs in exactly one orientation per word, so the last bound is at
most $h(p)Q/[s(q-s)\log 2]$. Adding the two estimates proves the
inequality. For a singleton indicator, the entropy is $(\log N)/N$
and each of the $s(q-s)$ pairs changing the chosen word contributes
$(\log 2)/N$ to the energy, proving equality.
\end{proof}

\section*{Formalization}
The Lean~4 project accompanying this paper addresses
Theorem~\ref{thm:main}. Its documentation lists the checked statements
and their hypotheses. The reduction to $m-1$ tests in
Corollary~\ref{cor:short} is a separate paper proof.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proofs, drafted the
manuscript, wrote the Lean code and performed internal AI reviews.
No independent human peer review is claimed.

\end{document}